\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,url}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}

\author{Xiao Yichen\\[3pt]\small Independent Researcher\\\small ORCID 0009-0004-8474-7298}
\date{}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{floorleftbig}{230A}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorleftBigg}{230A}
\pdfglyphtounicode{floorrightbig}{230B}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{floorrightBigg}{230B}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingleftBig}{2308}
\pdfglyphtounicode{ceilingleftbigg}{2308}
\pdfglyphtounicode{ceilingleftBigg}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{ceilingrightBig}{2309}
\pdfglyphtounicode{ceilingrightbigg}{2309}
\pdfglyphtounicode{ceilingrightBigg}{2309}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{angbracketleftbig}{27E8}
\pdfglyphtounicode{angbracketleftBig}{27E8}
\pdfglyphtounicode{angbracketleftbigg}{27E8}
\pdfglyphtounicode{angbracketleftBigg}{27E8}
\pdfglyphtounicode{angbracketrightbig}{27E9}
\pdfglyphtounicode{angbracketrightBig}{27E9}
\pdfglyphtounicode{angbracketrightbigg}{27E9}
\pdfglyphtounicode{angbracketrightBigg}{27E9}
\fi
\title{Two exceptional coefficients and a unique crossing on odd wheels}
\begin{document}
\maketitle
\begin{abstract}
For wheels with an odd rim of length at least five, we examine the intermediate estimate in Theorem 3.1, equation (10), of the first arXiv version of a paper by Wu, Ma and Lai. Only the constant and linear coefficients violate this intermediate estimate. Both do so for every such wheel. The difference has a unique positive zero. As the rim length grows, the zero decreases strictly, while its rescaled value increases strictly to $4\log(4/3)$. We give algebraic corrections and isolate the exponentially small effect of truncating a geometric series.\par\smallskip\noindent\textit{Keywords.} wheel graph, flow polynomial, coefficient comparison, positive root, asymptotic expansion.
\end{abstract}
\section{The coefficient comparison}
Use $F_G$ for the flow polynomial of a connected graph with $N$ vertices and cycle rank $\beta$. In the comparison of \cite[Theorem 3.1, equation (10)]{WML} let the distinguished root be the hub of a wheel, with all other vertices of degree three. Let $m\ge1$ be integral and put $j=2m+3$. There are $j$ rim vertices, $N=j+1$ vertices in total and $2j$ edges. The hub degree and cycle rank are both $j$. The graph is simple and remains connected after deleting at most two vertices. Use the spokes if the hub remains, and otherwise use the surviving rim.

For this instance the proposed coefficientwise comparison is
\[
             (-1)^j F_G(-t)\preceq(t+2)(t+3)(t+1)^{m+1}(t+4)^m.
\]
The issue concerns that intermediate estimate in the cited version. No conclusion about the main result of that paper follows here. The earlier comparison of \cite[Theorem 3.1]{DK} gives the constant upper bound 32 on the six-vertex wheel, which survives this example.

The wheel formula is tabulated in \cite{W}. We include its derivation to fix the rim-size convention. To see the count directly, orient the rim cyclically and the spokes outwards. For any abelian group of order $q$, conservation determines the spoke value as the difference of consecutive rim values. The hub equation telescopes. The rim values are nonzero and adjacent ones differ. Thus we count closed walks of length $j$ on a complete graph of order $q-1$, with a labelled starting position. For $q\ge2$ the adjacency matrix has eigenvalues $q-2$ once and $-1$ with multiplicity $q-2$. Taking the trace gives
\[
                   F_G(q)=(q-2)^j+(-1)^j(q-2).
\]
This holds polynomially since there is a cyclic group of every positive order.

Write $s=t+2$, $A=s^2$ and $P=(t+1)(t+2)(t+3)=s(A-1)$. Subtract the right polynomial from the left and use $(t+1)(t+4)=A+t$ to get
\[
 D_m(t)=s^{2m+3}-s-P(A+t)^m
      =P\left[\sum_{i=0}^m A^{m-i}-(A+t)^m\right].
\]
\section{The exact coefficient signs}
\begin{theorem}
The first two coefficients of $D_m$, in increasing order, are
\[
             2\cdot4^m-2,\qquad (m/2+1)4^m-1.
\]
Every coefficient from degree two through $2m+2$ is strictly negative. The coefficient of degree $2m+3$ vanishes.
\end{theorem}
The low coefficients follow by direct expansion. Set $C=s^{2m+1}$. Then
\[
           D_m=C-s-s(A-1)\sum_{i=1}^m\binom mi t^i A^{m-i}.
\]
Since $A-1-\tfrac34A=t+t^2/4$ has nonnegative coefficients, keeping just the $i=1$ term gives the coefficientwise upper bound $C-s-\tfrac{3m}4tC$. For $2\le r\le 2m+2$,
\[
       \frac{[t^r]C}{[t^{r-1}]C}
                 =\frac{2m+2-r}{2r}\le m/2 .
\]
The asserted strict signs follow. The leading terms cancel.

For instance $D_1$ has coefficient list $(6,5,-5,-5,-1,0)$. On this family the smallest nonnegative coefficient correction to the proposed majorant is exactly the affine polynomial consisting of the two displayed low terms.
\section{Unique crossings and their order}
\begin{theorem}
There is exactly one positive root $t_m$ of $D_m$. We have $t_1=1$ and $1/m<t_m<1$ for $m\ge2$. As $m$ increases, $t_m$ decreases strictly, while $x_m=mt_m$ increases strictly to $L=4\log(4/3)$.
\end{theorem}
By the coefficient signs, $D_m(t)/t$ decreases strictly on $t>0$ with limits of opposite sign. At $0<t\le1/m$, every $\binom mi t^i\le1$, with at least one strict inequality when $m\ge2$. At $t=1$ the inequalities reverse. Put $S_m=\sum_{i=0}^m A^{-i}$. At the root we have
\[
                        (1+t/A)^m=S_m .
\]
For fixed $t$ the ratios $S_i/S_{i-1}=1+A^{-i}/S_{i-1}$ strictly decrease. Hence $S_{m+1}/S_m<S_m^{1/m}$. Evaluating at $t_m$ gives $D_{m+1}(t_m)<0$.

For $0<t\le1$ write $u=t/s^2$ and set
\[
 a(t)=\frac{\log(1+u)}t,\quad
 F(x,t)=xa(t)+\log(1-s^{-2}),\quad F(x,0)=(x-L)/4.
\]
At $x=mt$, the difference $F(x,t)-\log(1-s^{-2m-2})$ has the opposite sign to $D_m(t)$. It vanishes at $t=t_m$.

For $0<x\le L$, $F(x,t)$ increases strictly in $t$. Indeed the trapezoid estimate for the integral of $1/(1+z)$ gives $\log(1+u)<u(2+u)/(2(1+u))$. Differentiating $a$ and inserting the estimate gives
\[
           -a'(t)<\frac{4s+1}{2s^2(s-1)(s+2)}.
\]
The derivative of the other term in $F$ is $2/[s(s^2-1)]$. Dividing by the preceding upper bound and subtracting $15/13$ gives
\[
 \frac{4s(s+2)}{(s+1)(4s+1)}-\frac{15}{13}
       =\frac{(3-s)(8s-5)}{13(s+1)(4s+1)}\ge0 .
\]
Also $L=8\sum_{j\ge0}7^{-2j-1}/(2j+1)<145/126<15/13$, by replacing all denominators $2j+1$ after the first by three. Thus $F(L,t_m)>0>F(x_m,t_m)$, giving $x_m<L$.

Fix $x=x_m$. As real $r\ge m$ increases, $F(x,x/r)$ decreases. For $s=2+x/r$,
\[
 \frac{d}{dr}[(r+1)\log s]=\log s-(1+1/r)(s-2)/s
                            \ge\log2-2/3>0.
\]
Here $r\ge1$ and $2<s\le3$, so $(1+1/r)(s-2)/s\le 2/3$. Also $2/3$ is the first term of the positive series for $\log2$. Therefore $\log(1-s^{-2r-2})$ increases. Taking $r=m+1$ gives $D_{m+1}(x_m/(m+1))>0$, proving $x_{m+1}>x_m$. Passing to the limit in the logarithmic equation using $t_m\to0$ proves the limit.
\section{The algebraic expansion and the finite tail}
Set $B(t)=-\log(1-s^{-2})/a(t)$. This is analytic near zero, with $B(0)=L$. Let $T(z)$ solve $T(z)=zB(T(z))$ analytically near zero with $T(0)=0$. Thus $T(1/m)$ for large $m$ corresponds to replacing the finite geometric sum by its infinite counterpart. Direct expansion gives
\[
 \begin{split}
 a(t)&=\tfrac14-\tfrac9{32}t+\tfrac{49}{192}t^2+O(t^3),\\
 -\log(1-s^{-2})&=\log(4/3)-\tfrac13t+\tfrac{11}{36}t^2+O(t^3).
 \end{split}
\]
It follows that $B(t)=L+a_1t+a_2t^2+O(t^3)$, where
$a_1=9L/8-4/3$ and $a_2=47L/192-5/18$.

Write $G_m(x)=F(x,x/m)$. Uniformly near $L$, $G_m'(x)=1/4+O(1/m)$. We have $G_m(mT(1/m))=0$ and $G_m(x_m)=O(4^{-m})$, so $x_m=mT(1/m)+O(4^{-m})=L+O(1/m)$. Consequently
\[
 (2+t_m)^{-2m-2}=4^{-m-1}e^{-L}(1+O(1/m)).
\]
Applying the mean value theorem again and using $e^{-L}=(3/4)^4$ gives
\[
 t_m-T(1/m)=-\frac{81}{256m}4^{-m}(1+O(1/m)).
\]
In particular, substituting the series for $B$ into the implicit equation,
\[
 t_m=\frac Lm+\frac{La_1}{m^2}
         +\frac{La_1^2+L^2a_2}{m^3}+O(m^{-4}).
\]
The leading error constant for the rescaled crossings is therefore
$\lim m(L-x_m)=L(4/3-9L/8)>0$.
\section*{Context and scope}
Our comparison concerns equation (10) on page~7 in the proof of Theorem~3.1 of \cite{WML}, version~1. We use the classical wheel formula \cite{W}. On the wheel with six vertices the constant term is 30 and the proposed bound is 24. The earlier bound of 32 from \cite{DK} survives this test. We draw no conclusion about the main theorem of \cite{WML}.

An earlier working note covers the same wheel count and constant term discrepancy for every odd rim of length at least five. We treat these results together here. This paper also studies the linear coefficient, the remaining signs and the unique positive zero of the difference. A separate study of graphs with one exceptional vertex uses the wheel formula for a different extremal problem.
\section*{Coverage and review}
The finite computation checked 17,024 coefficients for parameter values 1 through 128. These checks are finite. Two attempts at Lean formalization, for the coefficient signs and the wheel count, failed to compile. Neither provides a formal certificate. The flow interpretation, crossing and asymptotics rely on the written arguments.

\section*{Human and AI contributions}
Xiao Yichen set the research direction and objectives, organized the work, allocated computing resources, made interim research decisions, selected the result and managed dissemination.

OpenAI Codex contributed to the mathematical exploration and proof derivations, attempts at Lean formalization, implementation, computational checks, literature searches and preparation of the manuscript.

\end{document}